\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{thmtools,thm-restate}
\usepackage{booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}

\definecolor{linkblue}{rgb}{0.10,0.20,0.55}
\definecolor{citegreen}{rgb}{0.00,0.40,0.22}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=citegreen,
            urlcolor=linkblue,breaklinks=true,bookmarksnumbered=true,
            hypertexnames=false]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{openproblem}{Open Problem}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{openproblem}{Open Problem}{Open Problems}
\crefname{problem}{Problem}{Problems}
\numberwithin{equation}{section}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\tmm}{\tau_{\mathrm{mm}}}
\newcommand{\tmv}{\tau_{\mathrm{mv}}}
\DeclareMathOperator{\arccosh}{arccosh}

\hypersetup{pdftitle={Fast Matrix Multiplication and the Iteration Complexity of Quadratic Optimization},pdfauthor={Xiaoyu Li}}

\title{Fast Matrix Multiplication and the Iteration Complexity\\ of Quadratic Optimization}
\author{Xiaoyu Li\\[2pt]{\normalsize\href{mailto:xiaoyulics@gmail.com}{\texttt{xiaoyulics@gmail.com}}}}
\date{January 2027}

\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{empty}

\begin{abstract}
Fast matrix multiplication speeds up direct solvers, but the iterative
methods of optimization touch a matrix only through matrix--vector
products, and their lower bounds are statements about polynomial degree. We
ask how many such iterations one matrix product can replace. The task is to
minimize $f(x)=\tfrac12x^{\top}Ax-b^{\top}x$, for a symmetric $A$ with spectrum
in $[1/\kappa,1]$, to relative accuracy $\eps$: return $x$ with
$\|Ax-b\|\le\eps\|b\|$. A \emph{product program} accesses $A$ only through
matrix products, which cost $n^{\omega}$ with fast multiplication, and
matrix--vector products, called \emph{iterations}, which cost $n^2$ and
include the gradient evaluations of $f$; linear combinations are free, and
the coefficients may depend on $A$ and $b$. Let
$N=\lceil\arccosh(1/\eps)/\arccosh\frac{\kappa+1}{\kappa-1}\rceil
\approx\frac12\sqrt\kappa\ln(2/\eps)$, so that $N-1$ iterations are necessary
and sufficient without matrix products; lower bounds for adaptive
coefficients assume dimension $n\ge N$. We show that a program with $M$
matrix products needs at least $(N-1)/2^M$ iterations, and that an oblivious
program with at most $N/2^M+M$ of them exists: each matrix product halves the number of
iterations. The construction factors the Chebyshev residual polynomial
through repeated squaring and pays one iteration per squaring to undo the
evenness of polynomials in a squared operator. The optimal cost is therefore
that of $N-1$ iterations when $N\le\mu+1$, and that of
$\log_2(N/\mu)+\Theta(1)$ matrix products plus $O(\log(N/\mu))$ iterations
when $N\ge2\mu\ge4$, where $\mu$ is the ratio of their costs. With $\omega=9/4$
this means that matrix products help exactly when $\kappa$ exceeds about
$\sqrt n$, and that the optimal cost for $\kappa=n^{\gamma}$ is
$n^{2+\min\{\gamma/2,1/4\}+o(1)}$. When the output must
be an approximate inverse $X$ with $\|I-AX\|\le\eps$, as in Shampoo-type
preconditioners, the least number of products lies between $\log_2(N-1)$ and
$0.862\log_2\kappa+O(\log\log(1/\eps))$; steps of degree nine, whose
evaluation with three products we verify only numerically, would give
$0.789\log_2\kappa$. The model excludes divisions, access to individual
entries, and random starting vectors.
\end{abstract}

\newpage
\thispagestyle{empty}
\tableofcontents
\newpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:intro}

Two bodies of theory price the same computation in different currencies.
Optimization counts oracle calls. For a convex quadratic
$f(x)=\tfrac12x^{\top}Ax-b^{\top}x$ with condition number $\kappa$, the
gradient $Ax-b$ costs one matrix--vector product, and the classical lower
bound of Nemirovski and Yudin~\cite{nemirovski} says that about
$\sqrt\kappa\log(1/\eps)$ gradient evaluations are necessary and sufficient
to reduce the residual by a factor $\eps$; Chebyshev iteration and conjugate
gradients attain it~\cite{golubvarga,saad}. The argument is about polynomial
degree: after $k$ gradient steps the iterate is $q(A)b$ for a polynomial of
degree less than $k$. Fast matrix multiplication counts arithmetic. Strassen's
algorithm~\cite{strassen} and its successors~\cite{advxxz} multiply two
$n\times n$ matrices with $n^{\omega+o(1)}$ operations, and the exponent is now
known to be $\omega=9/4$~\cite{square}. Inversion costs the
same~\cite{bunchhopcroft}, and interior point methods for linear programming
now run in the current matrix multiplication time~\cite{cls,vdb,jswz}.

The two currencies meet in modern optimizers. Newton--Schulz
iterations~\cite{schulz}, which use nothing but matrix products, orthogonalize
gradients in the Muon optimizer~\cite{muon,polarexpress} and approximate the
inverse roots in Shampoo-type preconditioners~\cite{shampoo}; products are
used because fast algorithms and hardware accelerate them. Yet neither theory
says how many iterations of a first-order method a matrix product is worth. The oracle model has
no products, and the arithmetic model has no notion of the degree that
governs convergence.

The exchange rate is not obvious. A matrix product doubles the degree of the
polynomials one can form, whereas a matrix--vector product only adds to it,
so squaring looks exponentially cheaper. But a polynomial in $A^2$ is an even
function of $A$, and the function $1/\lambda$ that an optimizer must
approximate is not even: repeated squaring alone produces the wrong
polynomials. This paper determines the exchange rate for vector outputs up
to an additive $M$, and brackets the cost of producing the inverse matrix itself.

\subsection{The Problem}\label{sec:problem}

\paragraph{Instances and accuracy.}
For $\kappa>1$ let $\mathcal S_n(\kappa)$ denote the set of symmetric matrices
$A\in\mathbb R^{n\times n}$ whose eigenvalues all lie in $[1/\kappa,1]$. An
\emph{instance} is a pair $(A,b)$ with $A\in\mathcal S_n(\kappa)$ and
$b\in\mathbb R^n$. It defines the strongly convex quadratic
\[
 f(x)=\tfrac12x^{\top}Ax-b^{\top}x,
\]
with gradient $\nabla f(x)=Ax-b$ and minimizer $x^*=A^{-1}b$. A quadratic with
$\ell I\preceq A\preceq LI$ and known $L$ takes this form after division by
$L$, with $\kappa=L/\ell$. Vectors carry the Euclidean norm and matrices the
spectral norm, and methods start from $x_0=0$, where $\nabla f(0)=-b$. For
$0<\eps<1$, a vector $x$ is an \emph{$\eps$-solution} if
\[
 \|\nabla f(x)\|\le\eps\,\|\nabla f(0)\|,\qquad\text{that is,}\qquad
 \|b-Ax\|\le\eps\,\|b\|,
\]
and a matrix $X$ is an \emph{$\eps$-inverse} of $A$ if $\|I-AX\|\le\eps$; then
$Xb$ is an $\eps$-solution for every $b$. The residual is not special: our
results on $\eps$-solutions hold verbatim if the requirement is instead
$f(x)-f(x^*)\le\eps^2\bigl(f(0)-f(x^*)\bigr)$ or $\|x-x^*\|\le\eps\|x^*\|$
(\cref{rem:measures}).

\paragraph{Programs and costs.}
A \emph{product program} (\cref{def:program}) receives an instance $(A,b)$. It
keeps a list of matrices, initially $I$ and $A$, and a list of vectors,
initially $b$, and repeatedly appends one of the following:
\begin{enumerate}[(i)]
\item a linear combination of listed matrices, or of listed vectors, at no
  cost;
\item the product $PQ$ of two listed matrices, a \emph{matrix product}, at
  cost $\tmm$;
\item the product $Pv$ of a listed matrix and a listed vector, a
  \emph{matrix--vector product}, at cost $\tmv$.
\end{enumerate}
The output is a listed vector or a listed matrix. All arithmetic is exact,
coefficients are real, and computing them is not charged. The costs
$\tmm,\tmv>0$ are parameters of the model and may depend on $n$; we write
$\mu=\tmm/\tmv$. A program with $M$ matrix products and $V$ matrix--vector
products costs $M\tmm+V\tmv$, and an adaptive program (defined below), whose
instructions may vary with the instance, is charged its largest cost over the
instances. With fast multiplication $\tmm=n^{\omega+o(1)}$,
$\tmv=\Theta(n^2)$ and $\mu=n^{\omega-2+o(1)}$, which is $n^{1/4+o(1)}$ for
$\omega=9/4$.

We call matrix--vector products \emph{iterations}; Chebyshev iteration and
the Newton--Schulz iteration keep their usual names. In a program without matrix
products every listed matrix has the form $\alpha I+\beta A$, so each
iteration is one gradient evaluation, up to free combinations; Chebyshev
iteration, conjugate gradients and the heavy-ball method are such programs.
Once matrix products are available,
an iteration may instead apply a formed matrix, such as $2A^2-I$, to a vector,
at the same cost $\tmv$. The Newton--Schulz iteration is a program with matrix
products only.

A program is \emph{oblivious} if its instructions and coefficients depend only
on $n$, $\kappa$, $\eps$, $\tmm$ and $\tmv$, and \emph{adaptive} if they may be arbitrary
functions of the instance. Adaptive programs are charged only for products,
not for choosing coefficients, as in the lower bounds for Krylov methods, so
lower bounds against them are strong. Divisions, pivoting, access to
individual entries and random vectors are not available.

\begin{problem}[Solving with products]\label{prob:solve}
Let $n\ge1$, $\kappa>1$, $0<\eps<1$, and let $M\ge0$ be an integer. Let
$V_n(M)=V_n(M;\kappa,\eps)$ be the least $V$ such that some product program
returns an $\eps$-solution for every instance $(A,b)$ with
$A\in\mathcal S_n(\kappa)$, using at most $M$ matrix products and at most $V$
iterations on each. Let $C_n=C_n(\kappa,\eps)$ be the least cost of a program
that returns an $\eps$-solution for every such instance. Determine $V_n(M)$ and
$C_n$ for oblivious programs and for adaptive programs.
\end{problem}

We write $V^{\rm obl}_n$ and $C^{\rm obl}_n$ when the minimum is over oblivious
programs, and $V^{\rm ad}_n$ and $C^{\rm ad}_n$ when it is over adaptive ones;
since oblivious programs are adaptive, $V^{\rm ad}_n\le V^{\rm obl}_n$ and
$C^{\rm ad}_n\le C^{\rm obl}_n$. The function $M\mapsto V_n(M)$ is the
\emph{exchange rate} between matrix products and iterations. For $n\ge N$,
with $N$ as in \eqref{eq:N} below, $V^{\rm obl}_n(0)=V^{\rm ad}_n(0)=N-1$ is the
classical iteration complexity of first-order methods on quadratics
(\cref{thm:rate}).

\begin{problem}[Inverting with products]\label{prob:invert}
Let $n\ge1$, $\kappa>1$ and $0<\eps<1$. Determine the least number
$M_{\rm mat}(\kappa,\eps)$ of matrix products of an oblivious product program
that returns an $\eps$-inverse of every $A\in\mathcal S_n(\kappa)$, and the
corresponding number $M^{\rm ad}_{{\rm mat},n}(\kappa,\eps)$ for adaptive
programs.
\end{problem}

Oblivious quantities do not depend on $n$. The instructions of an oblivious
program compute $x=q(A)b$ or $X=q(A)$ for a polynomial $q$ that they fix; the
scalar instances $A=\lambda I$, with $b=e_1$, force
$\max_{[1/\kappa,1]}|1-\lambda q(\lambda)|\le\eps$, and then the same
instructions succeed in every dimension. This is why $M_{\rm mat}(\kappa,\eps)$
carries no index $n$, and $V^{\rm obl}_n(M)$ is likewise independent of $n$.
Iterations do not help in \cref{prob:invert}, because no listed matrix depends
on a listed vector.

\subsection{Our Results}\label{sec:results}

The answers are expressed through one number. Throughout, write
\begin{equation}\label{eq:N}
 c=\frac{\kappa+1}{\kappa-1},\qquad
 N=N(\kappa,\eps)=\Bigl\lceil\frac{\arccosh(1/\eps)}{\arccosh c}\Bigr\rceil,
\end{equation}
the least degree of a polynomial $r$ with $r(0)=1$ and $|r|\le\eps$ on
$[1/\kappa,1]$ (\cref{lem:extremal}); in particular
$\frac{\sqrt\kappa-1}2\ln\frac1\eps\le N\le\frac{\sqrt\kappa}2\ln\frac2\eps+1$.
We use the convention $\log_20=-\infty$, so that lower bounds of the form
$\log_2(N-1)$ are vacuous when $N=1$. Bounds with a term $O(\log\log(1/\eps))$
assume $\eps\le\frac14$, so that $\log_2\log_2(1/\eps)\ge1$ absorbs additive
constants; this loses nothing, because an $\eps$-solution or $\eps$-inverse is
also one for every larger $\eps$.

\begin{restatable}[Exchange rate]{theorem}{ThmRate}\label{thm:rate}
Let $\kappa>1$, $0<\eps<1$ and $N=N(\kappa,\eps)$.
\begin{enumerate}[(a)]
\item If a product program with $M$ matrix products and $V$ iterations
  returns an $\eps$-solution for every instance $(A,b)$ with
  $A\in\mathcal S_n(\kappa)$, then $V\cdot2^M\ge N-1$. This holds for
  oblivious programs in every dimension $n\ge1$, and for adaptive programs
  whenever $n\ge N$.
\item For every integer $M$ with $0\le M<\log_2N$ there is an oblivious
  product program with $M$ matrix products and at most
  $\lceil N/2^M\rceil+M-1$ iterations that returns an $\eps$-solution for
  every such instance, in every dimension $n\ge1$.
\end{enumerate}
In the notation of \cref{prob:solve}, for $0\le M<\log_2N$ and $n\ge N$,
\[
 \frac{N-1}{2^M}\ \le\ V^{\rm ad}_n(M)\ \le\ V^{\rm obl}_n(M)\ \le\
 \Bigl\lceil\frac N{2^M}\Bigr\rceil+M-1,
\]
and the lower bound on $V^{\rm obl}_n(M)$ holds for every $n\ge1$.
\end{restatable}

Without matrix products the theorem is the classical statement that $N-1$
iterations, that is, gradient evaluations, are necessary and sufficient. Each product halves this number,
up to an additive $M$, and adaptivity does not help as long as $n\ge N$,
exactly as for Krylov methods (\cref{rem:cg}). The upper bound is oblivious: it is a fixed polynomial in $A$, built
from the squarings $Y_{j+1}=2Y_j^2-I$ of an affine image of $A$ and applied to
$b$ through a factorization of the Chebyshev residual polynomial
(\cref{lem:squaring}). At the extreme, for $N\ge2$, $\lceil\log_2N\rceil-1$ products and
$\lceil\log_2N\rceil$ iterations suffice, so a linear system can
be solved with $\tfrac12\log_2\kappa+\log_2\ln(2/\eps)+O(1)$ products, which
matches the degree bound up to an additive $O(\log\log N)$
(\cref{cor:fewmv}).

\paragraph{Cost under fast matrix multiplication.}
The least cost $C_n$ of \cref{prob:solve} follows by optimizing $M$ in
\cref{thm:rate}, with $\mu=\tmm/\tmv$.

\begin{restatable}[Optimal cost]{corollary}{CorCost}\label{cor:cost}
Let $C^*$ be $C^{\rm obl}_n(\kappa,\eps)$, or $C^{\rm ad}_n(\kappa,\eps)$ when
$n\ge N$. If $N\le\mu+1$, then $C^*=(N-1)\tmv$. If $\mu\ge2$ and
$N\ge2\mu$, then
\[
 \log_2\frac{N-1}{\mu}+0.91\ \le\ \frac{C^*}{\tmm}\ \le\
 \log_2\frac N\mu+2+\frac{\log_2(N/\mu)+1}{\mu}.
\]
In particular, if $\kappa=n^{\gamma}$ for a constant $\gamma>0$ and
$n^{-O(1)}\le\eps\le1/2$, then
$C^{\rm obl}_n=n^{2+\min\{\gamma/2,\ \omega-2\}+o(1)}$, and for $\gamma<2$ the
same holds for $C^{\rm ad}_n$.
\end{restatable}

The two regimes meet at $\sqrt\kappa\log(1/\eps)\approx n^{\omega-2}$. Below
it, iterations alone are optimal and matrix products are useless; above it,
the optimal program spends a logarithmic number of products and about $\mu$
iterations, so it is within an $O(\log(N/\mu))$ factor of one matrix
multiplication. A direct solver with divisions costs $O(\tmm)$
regardless of $\kappa$~\cite{bunchhopcroft}, so the logarithm is the price of
working without division. The same frontier governs $k$ right-hand sides,
with $\tmv$ replaced by the cost of an $n\times n$ by $n\times k$ product
(\cref{prop:rhs}).

\paragraph{The exponent $9/4$.}
With $\omega=9/4$~\cite{square}, $\mu=n^{1/4+o(1)}$, and \cref{cor:cost} reads
\[
 C^{\rm obl}_n=n^{2+\min\{\gamma/2,\ 1/4\}+o(1)}
 \qquad\text{for }\kappa=n^{\gamma}\text{ and }n^{-O(1)}\le\eps\le\tfrac12 .
\]
Matrix products therefore help exactly when the condition number exceeds
$n^{1/2+o(1)}$. Below this threshold iterations alone are optimal among product
programs; above it the optimal programs cost $n^{9/4+o(1)}$, the price of one
matrix multiplication up to a factor $n^{o(1)}$, however large $\kappa$ is.
The previous bound $\omega<2.371339$~\cite{advxxz} placed the threshold at
$\kappa\approx n^{0.743}$, and since $9/4$ is the exact value of $\omega$,
faster multiplication cannot lower it further. With $n$ right-hand sides a
block iteration is itself an $n\times n$ matrix product, and \cref{prop:rhs}
with $\beta=1$ gives the cost $n^{9/4+o(1)}$ for every $\gamma>0$.

\paragraph{Matrix outputs.}
Newton steps need $A^{-1}b$ for one vector $b$, which \cref{thm:rate} prices.
Shampoo-type preconditioners and Newton--Schulz iterations instead produce an
$\eps$-inverse, the object of \cref{prob:invert}, and every factor they
accumulate into $X$ costs a matrix product.

\begin{restatable}[Inverting with products]{theorem}{ThmInverse}\label{thm:inverse}
For $n\ge1$, $\kappa>1$ and $0<\eps<1$,
\[
 \log_2(N-1)\ \le\ M_{\rm mat}(\kappa,\eps)\ \le\
 4\lceil\log_{25}\kappa\rceil+4\bigl\lceil\log_5\max\{1,4\ln(1/\eps)\}\bigr\rceil-2 .
\]
The lower bound also holds for $M^{\rm ad}_{{\rm mat},n}(\kappa,\eps)$ whenever
$n\ge N$. Hence $\tfrac12\log_2\kappa-O(1)\le M_{\rm mat}(\kappa,\tfrac12)\le
\frac4{\log_225}\log_2\kappa+O(1)$, and $4/\log_225<0.8614$.
\end{restatable}

The upper bound uses residual-polynomial steps $X\leftarrow X\psi(I-AX)$ in
which $\psi$ is the divided difference of a scaled Chebyshev polynomial of
degree five. Such a step divides the effective condition number by $25$, and
every real quartic can be evaluated with two matrix products
(\cref{lem:quartic}), so a step costs four products. The Newton--Schulz
iteration needs $2\log_2\kappa$ products, and with optimal scaling
$\log_2\kappa$ (\cref{sec:inverse}). Steps of degree nine would give
$\frac5{\log_281}\log_2\kappa<0.789\log_2\kappa$ if the degree-eight
polynomials they require can be evaluated with three real products; we verify
this numerically at $30$ sample values of the parameter but do not prove it
(\cref{prop:degree8}). \Cref{tab:summary} collects the bounds.

\begin{table}[t]
\centering
\caption{Matrix products and iterations for $\eps$-solutions (vector output,
\cref{prob:solve}) and $\eps$-inverses (matrix output, \cref{prob:invert}) on
$\mathcal S_n(\kappa)$, with $N\approx\frac12\sqrt\kappa\ln(2/\eps)$. Constants in the lower part are
products per $\log_2\kappa$ as $\kappa\to\infty$ with $\eps$ fixed.}
\label{tab:summary}
\begin{tabular}{@{}llll@{}}
\toprule
Output & Resource & Bound & Source\\
\midrule
vector & iterations, no products & $N-1$ & \cite{nemirovski,golubvarga}\\
vector & iterations with $M$ products & $[\,\frac{N-1}{2^M},\ \frac N{2^M}+M\,]$ & \cref{thm:rate}\\
vector & products, $O(\log N)$ iterations & $\log_2N\pm O(\log\log N)$ & \cref{cor:fewmv}\\
\midrule
matrix & products, lower bound & $\tfrac12$ & \cref{thm:inverse}\\
matrix & Newton--Schulz & $2$ & \cite{schulz}\\
matrix & scaled Newton--Schulz, Chebyshev steps & $1$ & \cite{panschreiber}, \cref{sec:steps}\\
matrix & cubic residual steps & $3/\log_29<0.947$ & \cref{thm:steps}\\
matrix & quartic-evaluated steps & $4/\log_225<0.862$ & \cref{thm:inverse}\\
matrix & degree-eight steps (numerical) & $5/\log_281<0.789$ & \cref{prop:degree8}\\
matrix & squaring chains (conjectured) & $>\tfrac12$ & \cref{conj:chains}\\
\bottomrule
\end{tabular}
\end{table}

The gap between $\tfrac12$ and $0.862$ is the main open question of this paper:
is producing the inverse matrix harder than solving a linear system, when both
are measured in matrix products? For the restricted class of \emph{squaring
chains}, in which every product squares a combination of the previous matrix
and the identity, numerical optimization suggests that the answer is yes
(\cref{conj:chains}).

\subsection{Related Work}\label{sec:related}

\paragraph{Oracle lower bounds.}
The degree argument for quadratics goes back to Nemirovski and
Yudin~\cite{nemirovski}; see also Nesterov's text~\cite{nesterov}. Recent work
determines the matrix--vector complexity of linear systems for randomized
algorithms that may query arbitrary vectors~\cite{dem}, and Shamir gives a
short proof through the extremal property of Chebyshev
polynomials~\cite{shamir}. Both stay in the matrix--vector model. Our lower
bound is the same degree argument with matrix products added; the point of
\cref{thm:rate} is that it is tight.

\paragraph{Fast matrix multiplication and linear algebra.}
Inversion and solving reduce to multiplication with divisions~\cite{strassen,
bunchhopcroft}, and fast linear algebra can be made numerically
stable~\cite{ddh}. Keller-Gehrig computes the Krylov matrix
$[b,Ab,\dots,A^{n-1}b]$ by repeated squaring in $O(n^{\omega}\log n)$
time~\cite{kellergehrig}, and Pan and Reif solve well-conditioned systems in
polylogarithmic parallel time by Newton's iteration~\cite{panreif}. Interior
point methods that run in matrix multiplication time~\cite{cls,vdb,jswz} use
fast multiplication for the linear algebra inside each step; they are not
product programs, because they invert.

\paragraph{Evaluating polynomials with few products.}
Paterson and Stockmeyer showed that a polynomial of degree $d$ can be evaluated
with about $2\sqrt d$ non-scalar multiplications and that most polynomials need
$\sqrt d$~\cite{patersonstockmeyer}; see also~\cite{fasi,higham}. Sastre
evaluates polynomials of degree eight with three matrix
products~\cite{sastre}, and Jarlebring and coauthors optimize computational
graphs of products for matrix functions~\cite{jfr}. The set of polynomials
computable with $m$ products has dimension $m^2$~\cite{jl}. These works
target exact evaluation or a fixed function; we ask how the number of products
must grow with the condition number.

\paragraph{Newton--Schulz and its accelerations.}
The Newton--Schulz iteration~\cite{schulz} squares the residual with two
products per step. Pan and Schreiber scale it and accelerate it with Chebyshev
and cubic polynomials~\cite{panschreiber}; we could not consult the full text
and do not claim that the constants $1$ and $3/\log_29$ of \cref{tab:summary}
are new. For the polar factor and the matrix sign function, compositions of
minimax polynomials are optimal among schedules with prescribed
degrees~\cite{polarexpress,cans}, Zolotarev's rational functions compose
exactly~\cite{nakatsukasafreund}, and in homomorphic encryption composite
polynomials approximate the sign function with an optimal number of
multiplications up to constant factors~\cite{cheonkimkim}. We found no bound
that expresses the number of products for the inverse per factor of the
condition number, nor a tradeoff between matrix products and matrix--vector
products of the kind in \cref{thm:rate}.

\paragraph{Organization.}
\Cref{sec:overview} explains the ideas. \Cref{sec:prelims} defines product
programs and collects facts about Chebyshev polynomials. \Cref{sec:rate}
proves \cref{thm:rate}, \cref{sec:cost} derives the costs, and
\cref{sec:inverse} treats matrix outputs. \Cref{sec:open} lists open problems.

\section{Technical Overview}\label{sec:overview}

\paragraph{Degree accounting.}
Every matrix a product program forms is a polynomial in $A$, and a product of
two matrices adds their degrees, so after $i$ products the degree is at most
$2^i$. A matrix--vector product adds the degree of the matrix to the degree of
the vector. With $M$ products and $V$ matrix--vector products the output is
$q(A)b$ with $\deg q\le V2^M$, and the residual $b-Ax$ is $r(A)b$ with
$r(\lambda)=1-\lambda q(\lambda)$ and $r(0)=1$. Chebyshev's extremal property
forces $\deg r\ge N$, which gives the lower bound $V2^M\ge N-1$. For adaptive
programs the polynomial may depend on the instance, so one fixed hard instance
must defeat every polynomial at once; we place the eigenvalues at the extremal
points of the Chebyshev polynomial and weight them so that the weighted
residual of every admissible polynomial is at least the minimax value
(\cref{lem:weights}).

\paragraph{Why squaring alone fails.}
The optimal residual polynomial is $r_D(\lambda)=T_D(y(\lambda))/T_D(c)$, where
$y(\lambda)=(1+a-2\lambda)/(1-a)$ maps $[a,1]$ onto $[-1,1]$ and $a=1/\kappa$.
For $D=m2^s$ the composition rule $T_{m2^s}=T_m\circ T_{2^s}$ and the doubling
formula $T_2(y)=2y^2-1$ compute $T_D(y)$ from $s$ squarings and a polynomial
of degree $m$. But the program needs $q=(1-r_D)/\lambda$, not $r_D$, and
dividing by $\lambda$ destroys the composition structure: a polynomial in the
squared operator $Y_1=2Y_0^2-I$ is even in $Y_0$, and $q$ is not.

\paragraph{The squaring factorization.}
The remedy is one extra matrix--vector product per squaring. Put
$c_j=T_{2^j}(c)$ and $y_j=T_{2^j}(y)$. From
$y_{j+1}-c_{j+1}=2(y_j-c_j)(y_j+c_j)$ and $c-y(\lambda)=2\lambda/(1-a)$ we get
\begin{equation}\label{eq:factor-overview}
 \lambda\,q(\lambda)=\frac{T_D(c)-T_D(y)}{T_D(c)}
 =\frac{2^{s+1}\lambda}{(1-a)T_D(c)}\ \prod_{j=0}^{s-1}(y_j+c_j)\cdot G_m(y_s),
\end{equation}
where $G_m$ is the divided difference of $T_m$ at $c_s$, a polynomial of
degree $m-1$. Dividing by $\lambda$ is now exact. The program forms
$Y_1,\dots,Y_s$ by $s$ products, applies $G_m(Y_s)$ to $b$ by $m-1$
matrix--vector products, using the three-term recurrence of the Chebyshev
polynomials, and then applies the $s$ linear factors by $s$ more
(\cref{fig:ladder}). The degree reached is $m2^s$ with
$s+m-1$ matrix--vector products, against $m2^s-1$ without products. For
instance, with one product a Chebyshev residual of degree $2m$ costs $m$
iterations instead of $2m-1$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.05cm,
  mat/.style={draw,rounded corners=2pt,minimum width=1.05cm,minimum height=0.6cm,inner sep=2pt,font=\small},
  vec/.style={draw,circle,minimum size=0.55cm,inner sep=0pt,font=\small},
  prod/.style={-{Stealth[length=2.2mm]},thick},
  mv/.style={-{Stealth[length=2.2mm]},densely dashed}]
\node[mat] (Y0) at (6.6,1.2) {$Y_0$};
\node[mat] (Y1) at (5.0,1.2) {$Y_1$};
\node (dots) at (3.75,1.2) {$\cdots$};
\node[mat] (Ys1) at (2.5,1.2) {$Y_{s-1}$};
\node[mat] (Ys) at (0.6,1.2) {$Y_s$};
\draw[prod] (Y0) -- node[above,font=\scriptsize]{$2Y_0^2-I$} (Y1);
\draw[prod] (Y1) -- (dots);
\draw[prod] (dots) -- (Ys1);
\draw[prod] (Ys1) -- node[above,font=\scriptsize]{$2Y_{s-1}^2-I$} (Ys);
\node[vec] (b) at (-0.9,0) {$b$};
\node[vec] (z0) at (1.6,0) {};
\node[vec] (z1) at (3.3,0) {};
\node (zd) at (4.2,0) {$\cdots$};
\node[vec] (z2) at (5.0,0) {};
\node[vec] (x) at (7.7,0) {$x$};
\draw[mv] (b) -- node[below,font=\scriptsize]{$G_m(Y_s)$} (z0);
\draw[mv] (z0) -- node[below,font=\scriptsize]{$Y_{s-1}+c_{s-1}$} (z1);
\draw[mv] (z1) -- (zd);
\draw[mv] (zd) -- (z2);
\draw[mv] (z2) -- node[below,font=\scriptsize]{$Y_0+c_0$} (x);
\draw[densely dotted,gray] (Ys) -- (0.35,0.25);
\draw[densely dotted,gray] (Ys1) -- (2.45,0.25);
\draw[densely dotted,gray] (Y0) -- (6.35,0.25);
\end{tikzpicture}
\caption{The squaring ladder. Solid arrows are matrix products ($s$ in all),
which form $Y_j=T_{2^j}(Y_0)$ from right to left. Dashed arrows are
matrix--vector products, applied from left to right: $m-1$ for $G_m(Y_s)$,
then one per linear factor $Y_j+c_jI$. The output has Chebyshev residual of
degree $m2^s$ (\cref{lem:squaring}).}
\label{fig:ladder}
\end{figure}

\paragraph{Matrix outputs.}
If the output is a matrix, the linear factors in \eqref{eq:factor-overview}
must be multiplied into $X$, which costs a product each; the ladder then gives
$2\log_2N\approx\log_2\kappa$ products. We instead use steps
$X\leftarrow X\psi(R)$ with $R=I-AX$. If the spectrum of $R$ lies in
$[-h,h]$, the best choice makes $1-(1-\rho)\psi(\rho)$ a scaled Chebyshev
polynomial of degree $t$, and because $T_t'(1)=t^2$ the gap $1-h$ grows by a
factor close to $t^2$ per step. A step costs two products plus the cost of
$\psi(R)$, which has degree $t-1$. For $t=5$ the quartic $\psi$ costs two
products, giving $4/\log_2 25$ products per factor two of $\kappa$. Whether
some program reaches the degree bound $\tfrac12$ is open.

\section{Preliminaries}\label{sec:prelims}

\subsection{Product programs}

\begin{definition}[Product programs]\label{def:program}
Fix $n$. A \emph{product program} receives a symmetric matrix
$A\in\mathbb R^{n\times n}$ and a vector $b\in\mathbb R^n$. It keeps a list of
matrices, initially $(I,A)$, and a list of vectors, initially $(b)$, and
executes instructions, each of which appends one of the following:
\begin{enumerate}[(i)]
\item a linear combination of listed matrices, or of listed vectors;
\item the product $PQ$ of two listed matrices, called a \emph{matrix product};
\item the product $Pv$ of a listed matrix and a listed vector, called a
  \emph{matrix--vector product}.
\end{enumerate}
The output is a listed vector (\emph{vector output}) or a listed matrix
(\emph{matrix output}). The program is \emph{oblivious} if its instructions and
coefficients are fixed in advance (they may depend on $n$, $\kappa$, $\eps$,
$\tmm$ and $\tmv$), and \emph{adaptive} if the number and kinds of
instructions, the listed items they use, and the coefficients may be arbitrary
functions of $A$ and $b$. Arithmetic is exact and coefficients are real. We
write $M$ for the number of matrix products and $V$ for the number of
matrix--vector products, or \emph{iterations}. For an oblivious program these
numbers are fixed, and its \emph{cost} is $M\tmm+V\tmv$. For an adaptive
program let $M(A,b)$ and $V(A,b)$ be the numbers it uses on the instance
$(A,b)$; it uses at most $M$ products and $V$ iterations if $M(A,b)\le M$ and
$V(A,b)\le V$ on every instance of the class under consideration, and its cost
is the supremum of $M(A,b)\tmm+V(A,b)\tmv$ over that class.
\end{definition}

The quantities $V_n(M)$, $C_n$ and $M_{\rm mat}$ of \cref{prob:solve,prob:invert}
are minima of $V$, of the cost and of $M$ over programs whose output is an
$\eps$-solution, respectively an $\eps$-inverse, for every instance with
$A\in\mathcal S_n(\kappa)$. For $f(x)=\frac12x^{\top}Ax-b^{\top}x$ the gradient
at a listed vector $x$ is $Ax-b$, one matrix--vector product, so a first-order
method for quadratics whose step sizes and momentum coefficients depend on the
data is an adaptive product program with $M=0$.

The cost ignores linear combinations. Every program we construct forms
$O(M+1)$ combinations of $O(1)$ matrices each and combines $O(V+1)$ vectors in
all. When $\tmm\ge\tmv\ge n^2$, charging $n^2$ per matrix term and $n$ per vector
term would therefore change its cost by at most a constant factor, provided it
uses at least one product of either kind.

\subsection{Chebyshev polynomials}

The Chebyshev polynomials satisfy $T_0=1$, $T_1(y)=y$ and
$T_{k+1}(y)=2yT_k(y)-T_{k-1}(y)$. We use the following standard
facts~\cite{rivlin}.

\begin{lemma}\label{lem:cheb}
Let $k,l\ge0$.
\begin{enumerate}[(a)]
\item $T_k\circ T_l=T_{kl}$; in particular $T_{2l}(y)=2T_l(y)^2-1$.
\item $|T_k|\le1$ on $[-1,1]$, and $T_k(\cos(i\pi/k))=(-1)^i$ for
  $0\le i\le k$ and $k\ge1$.
\item For $y\ge1$, $T_k(y)=\cosh(k\arccosh y)$, which is increasing in $k$
  and in $y$, and $T_k(y)\ge\frac12y^k$.
\item For $\eta\ge0$, $T_k(1+\eta)\ge1+k^2\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a)--(c) follow from $T_k(\cos\theta)=\cos k\theta$ and
$T_k(\cosh\theta)=\cosh k\theta$; for the last bound in (c) write
$\cosh(k\theta)\ge\frac12e^{k\theta}$ and
$e^{\theta}=y+\sqrt{y^2-1}\ge y$. For (d), every derivative of $T_k$ is
nonnegative on $[1,\infty)$, since all zeros of $T_k$ and of its derivatives
lie in $(-1,1)$ and the leading coefficient is positive. Hence $T_k$ is convex
there and lies above its tangent at $1$, whose slope is $T_k'(1)=k^2$.
\end{proof}

Fix $a=1/\kappa$ and the affine map $y(\lambda)=(1+a-2\lambda)/(1-a)$, which
sends $[a,1]$ onto $[-1,1]$ and $0$ to $c=(1+a)/(1-a)$, the number in
\eqref{eq:N}.

\begin{lemma}[Chebyshev extremal property]\label{lem:extremal}
Let $D\ge0$. Every polynomial $r$ of degree at most $D$ with $r(0)=1$ satisfies
$\max_{[a,1]}|r|\ge1/T_D(c)$, with equality for
$r_D^*(\lambda)=T_D(y(\lambda))/T_D(c)$. Consequently such a polynomial with
$\max_{[a,1]}|r|\le\eps$ exists if and only if $D\ge N(\kappa,\eps)$.
\end{lemma}

\begin{proof}
The polynomial $r_D^*$ has $r_D^*(0)=1$, and by \cref{lem:cheb}(b) it attains
$\pm1/T_D(c)$ with alternating signs at the $D+1$ points
$\lambda_0<\dots<\lambda_D$ of $[a,1]$ where $y(\lambda_i)=\cos(i\pi/D)$. If
$\max|r|<1/T_D(c)$, then $r_D^*-r$ has the sign of $r_D^*$ at these points and
therefore $D$ zeros in $(a,1)$, besides the zero at $0$; a nonzero polynomial
of degree at most $D$ cannot have $D+1$ zeros, so $r=r_D^*$, a contradiction.
The last assertion follows because $T_D(c)$ increases with $D$ and $N$ is the
least $D$ with $T_D(c)\ge1/\eps$.
\end{proof}

\begin{lemma}\label{lem:Nsize}
For $\kappa>1$ and $0<\eps<1$,
$\frac{\sqrt\kappa-1}{2}\ln\frac1\eps\le N(\kappa,\eps)\le
\frac{\sqrt\kappa}2\ln\frac2\eps+1$.
\end{lemma}

\begin{proof}
One checks $\cosh\theta=c$ for $e^{\theta}=(\sqrt\kappa+1)/(\sqrt\kappa-1)$, so
$\arccosh c=2\operatorname{artanh}(1/\sqrt\kappa)$. For $0<x<1$ the series
gives $x\le\operatorname{artanh}x\le x/(1-x)$, hence
$2/\sqrt\kappa\le\arccosh c\le2/(\sqrt\kappa-1)$. Together with
$\ln(1/\eps)\le\arccosh(1/\eps)\le\ln(2/\eps)$ this bounds the quotient in
\eqref{eq:N}.
\end{proof}

\section{The Exchange Rate}\label{sec:rate}

This section proves \cref{thm:rate}: the lower bound by degree accounting and
a weighted extremal instance, the upper bound by the squaring ladder.

\subsection{Lower bound}

\begin{lemma}[Degree accounting]\label{lem:degree}
In every product program, including adaptive ones, each matrix listed after
$i$ matrix products equals $p(A)$ for a polynomial $p$ of degree at most $2^i$,
and the output vector equals $q(A)b$ for a polynomial $q$ of degree at most
$V2^M$. The coefficients of $p$ and $q$ may depend on $A$ and $b$.
\end{lemma}

\begin{proof}
The initial matrices $I$ and $A$ have degree $0$ and $1$. A linear combination
does not raise the largest degree, and the product of two matrices of degree at
most $2^{i-1}$ has degree at most $2^i$; induction on $i$ gives the first
claim. Every listed vector is $q(A)b$ for some polynomial $q$, initially
$q=1$. A linear combination does not raise the largest degree, and a
matrix--vector product raises it by at most the degree of the matrix, which is
at most $2^M$. After $V$ such products the degree is at most $V2^M$.
\end{proof}

For adaptive programs the polynomial $q$ may be chosen after seeing the
instance, so we need an instance on which every polynomial of low degree
fails.

\begin{lemma}[A weighted extremal instance]\label{lem:weights}
Let $D\ge1$ and let $\lambda_0<\dots<\lambda_D$ be the points in $[a,1]$ with
$y(\lambda_i)=\cos(i\pi/D)$. There are weights $w_i>0$ with $\sum_iw_i=1$
such that every polynomial $r$ of degree at most $D$ with $r(0)=1$ satisfies
\[
 \sum_{i=0}^{D}w_i\,r(\lambda_i)^2\ \ge\ T_D(c)^{-2}.
\]
\end{lemma}

\begin{proof}
The plan is to find a linear functional that takes the same value on all
admissible $r$ and is dominated by the weighted $\ell_2$ norm. Put
$u_i=1/\bigl(\lambda_i\prod_{j\ne i}(\lambda_i-\lambda_j)\bigr)$.

\emph{Vanishing on polynomials with $p(0)=0$.} Let $p$ have degree at most $D$
and $p(0)=0$, so $p(\lambda)=\lambda\pi(\lambda)$ with $\deg\pi\le D-1$. Then
$\sum_iu_ip(\lambda_i)=\sum_i\pi(\lambda_i)/\prod_{j\ne i}(\lambda_i-\lambda_j)$
is the divided difference of $\pi$ at the $D+1$ points, that is, the leading
coefficient of the interpolant of degree $D$, which is zero because
$\deg\pi\le D-1$.

\emph{Constant value.} Let $r$ be admissible. Since $r-r_D^*$ vanishes at $0$,
the vanishing property gives $\sum_iu_ir(\lambda_i)=\sum_iu_ir_D^*(\lambda_i)$.
The sign of $\prod_{j\ne i}(\lambda_i-\lambda_j)$ is $(-1)^{D-i}$ and
$\lambda_i>0$, so $u_i$ has sign $(-1)^{D-i}$. The map $y$ is decreasing, so
$r_D^*(\lambda_i)=(-1)^i/T_D(c)$ by \cref{lem:cheb}(b). Every term
$u_ir_D^*(\lambda_i)$ therefore has sign $(-1)^D$, and with
$w_i=|u_i|/\sum_j|u_j|$,
\[
 \Bigl|\sum_iw_i\,(-1)^{D-i}\,r(\lambda_i)\Bigr|
 =\sum_iw_i\,|r_D^*(\lambda_i)|=\frac1{T_D(c)}.
\]

\emph{Conclusion.} The left side is at most $\sum_iw_i|r(\lambda_i)|$, which is
at most $(\sum_iw_ir(\lambda_i)^2)^{1/2}$ by the Cauchy--Schwarz inequality and
$\sum_iw_i=1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rate}(a)]
By \cref{lem:degree} the output is $x=q(A)b$ with $\deg q\le V2^M$, and
$b-Ax=r(A)b$ with $r(\lambda)=1-\lambda q(\lambda)$, so $r(0)=1$ and
$\deg r\le V2^M+1$. Suppose that $V2^M\le N-2$, so that $D=N-1$ satisfies
$\deg r\le D$ and $D\ge1$; the case $N=1$ is trivial. By the minimality of $N$,
$T_D(c)<1/\eps$.

\emph{Oblivious programs.} Here $r$ does not depend on the instance. In
dimension $n$, take $A=\lambda I$ for $\lambda\in[a,1]$ and $b=e_1$; then
$\|b-Ax\|=|r(\lambda)|$, so $\max_{[a,1]}|r|\le\eps$, which contradicts
\cref{lem:extremal} because $\deg r<N$.

\emph{Adaptive programs.} Let $n\ge N=D+1$. Take the points $\lambda_i$ and
weights $w_i$ of \cref{lem:weights}, let $A$ be diagonal with entries
$\lambda_0,\dots,\lambda_D$ followed by $n-D-1$ entries equal to $1$, and let
$b=(\sqrt{w_0},\dots,\sqrt{w_D},0,\dots,0)$, a unit vector. Apply the argument
above with $M$ and $V$ the numbers the program uses on this instance. Whatever
polynomial the program produces there,
$\|b-Ax\|^2=\sum_iw_ir(\lambda_i)^2\ge T_D(c)^{-2}>\eps^2$ by
\cref{lem:weights}, a contradiction. Since the instance depends only on $n$,
$\kappa$ and $\eps$, the argument shows more: every adaptive program that
returns an $\eps$-solution on this single instance uses there numbers $M$ and
$V$ with $V2^M\ge N-1$.
\end{proof}

\subsection{The squaring ladder}

\begin{lemma}[Squaring factorization]\label{lem:squaring}
Let $s\ge0$ and $m\ge1$, put $c_j=T_{2^j}(c)$, and for a variable $y$ put
$y_j=T_{2^j}(y)$. Let $G_m(z)=(T_m(c_s)-T_m(z))/(c_s-z)$, a polynomial of
degree $m-1$. Then
\begin{equation}\label{eq:squaring}
 T_{m2^s}(c)-T_{m2^s}(y)=2^s\,(c-y)\prod_{j=0}^{s-1}(y_j+c_j)\cdot G_m(y_s).
\end{equation}
Moreover, with the Chebyshev polynomials of the second kind, $U_0=1$,
$U_1(x)=2x$ and $U_{k+1}(x)=2xU_k(x)-U_{k-1}(x)$,
\begin{equation}\label{eq:Gexpansion}
 G_m(z)=U_{m-1}(c_s)+2\sum_{i=1}^{m-1}U_{m-1-i}(c_s)\,T_i(z).
\end{equation}
\end{lemma}

\begin{proof}
By \cref{lem:cheb}(a), $y_{j+1}=2y_j^2-1$ and $c_{j+1}=2c_j^2-1$, so
$c_{j+1}-y_{j+1}=2(c_j-y_j)(c_j+y_j)$. Induction on $s$ gives
$c_s-y_s=2^s(c-y)\prod_{j<s}(y_j+c_j)$. Since $T_{m2^s}=T_m\circ T_{2^s}$,
the left side of \eqref{eq:squaring} equals $T_m(c_s)-T_m(y_s)=(c_s-y_s)
G_m(y_s)$.

For \eqref{eq:Gexpansion} compare generating functions in a formal variable
$\tau$. The recurrences give $\sum_{k\ge0}T_k(z)\tau^k=(1-\tau z)/(1-2\tau
z+\tau^2)$ and $\sum_{k\ge0}U_k(x)\tau^k=1/(1-2\tau x+\tau^2)$. Subtracting
the first identity at $z$ from the same identity at $x$ and simplifying the
numerator gives
\[
 \sum_{m\ge1}\bigl(T_m(x)-T_m(z)\bigr)\tau^m
 =\frac{(x-z)\,\tau(1-\tau^2)}{(1-2\tau x+\tau^2)(1-2\tau z+\tau^2)}.
\]
On the other side, $1+2\sum_{i\ge1}T_i(z)\tau^i=(1-\tau^2)/(1-2\tau
z+\tau^2)$, so the generating function of the right side of
\eqref{eq:Gexpansion}, with $x$ in place of $c_s$, is
$\tau\sum_kU_k(x)\tau^k\cdot(1+2\sum_{i\ge1}T_i(z)\tau^i)$, which is the
display divided by $x-z$. Comparing coefficients of $\tau^m$ and setting
$x=c_s$ proves \eqref{eq:Gexpansion}.
\end{proof}

\begin{proof}[Proof of \cref{thm:rate}(b)]
Let $0\le M<\log_2N$, put $s=M$ and $m=\lceil N/2^M\rceil$, so $m\ge2$ and
$D=m2^s\ge N$. The program is the ladder of \cref{fig:ladder}.
\begin{enumerate}[1.]
\item Form $Y_0=((1+a)I-2A)/(1-a)$ and $Y_{j+1}=2Y_j^2-I$ for $j<s$: this uses
  $s$ matrix products, and $Y_j=y_j(A)$ with $y_j=T_{2^j}\circ y$.
\item Form $v_i=T_i(Y_s)b$ for $i\le m-1$ by $v_0=b$, $v_1=Y_sb$ and
  $v_{i+1}=2Y_sv_i-v_{i-1}$, using $m-1$ matrix--vector products, and set
  $z=U_{m-1}(c_s)b+2\sum_{i=1}^{m-1}U_{m-1-i}(c_s)v_i$, which equals
  $G_m(Y_s)b$ by \eqref{eq:Gexpansion}.
\item For $j=s-1,s-2,\dots,0$, replace $z$ by $Y_jz+c_jz$: this uses $s$
  matrix--vector products.
\item Return $x=2^{s+1}z/((1-a)T_D(c))$.
\end{enumerate}
The program is oblivious and uses $M$ matrix products and $s+m-1=
\lceil N/2^M\rceil+M-1$ matrix--vector products. By construction
$x=q(A)b$ with $q(\lambda)=\frac{2^{s+1}}{(1-a)T_D(c)}\prod_{j<s}
(y_j(\lambda)+c_j)\,G_m(y_s(\lambda))$. Apply \eqref{eq:squaring} with
$y=y(\lambda)$, note $c-y(\lambda)=2\lambda/(1-a)$, and divide by $T_D(c)$:
\[
 1-\lambda q(\lambda)=\frac{T_D(y(\lambda))}{T_D(c)}=r_D^*(\lambda).
\]
For every symmetric $A$ with spectrum in $[a,1]$ this gives
$\|b-Ax\|=\|r_D^*(A)b\|\le\|b\|/T_D(c)\le\eps\|b\|$, because $D\ge N$.
\end{proof}

\begin{remark}[Finite precision]\label{rem:precision}
The matrices $Y_j$ have spectra in $[-1,1]$, but the doubling map
$y\mapsto2y^2-1$ has derivative $4$ at $y=\pm1$, so a perturbation of $Y_0$
can grow by a factor up to $4^s<4(N/m)^2$ before it reaches $Y_s$, as in
other squaring methods. Two choices in the program matter in floating point.
First, $G_m(Y_s)b$ is a combination of the bounded vectors $T_i(Y_s)b$ with
scalar weights, so no large vector is multiplied by a matrix. Second, $G_m$
is applied before the linear factors. On an eigenvector with eigenvalue $1$
the factor $Y_0+c_0I$ equals $2a/(1-a)$, while for $s\ge1$ the later factors
are as large there as on the eigenvector with eigenvalue $a$; in the opposite
order, rounding errors that enter this direction after the small factor are
multiplied by the large ones. In double precision the companion script
reproduces the guarantee on dense $10\times10$ matrices for
$(\kappa,\eps)=(10^2,10^{-6})$, $(10^4,10^{-8})$, $(10^6,10^{-6})$ and
$(10^8,10^{-6})$ at every admissible $M$; with the opposite order the
residual exceeds $\eps$ by a factor of about $10^4$ at $(10^8,10^{-6})$. We do
not analyze rounding further.
\end{remark}

\begin{remark}[Other accuracy measures]\label{rem:measures}
For a real number $\theta$ call $x$ an $\eps$-solution in the $\theta$-norm if
$\|A^{\theta}(x-x^*)\|\le\eps\|A^{\theta}x^*\|$. The residual criterion is
$\theta=1$. The case $\theta=\frac12$ is
$f(x)-f(x^*)\le\eps^2(f(0)-f(x^*))$, because
$f(x)-f(x^*)=\frac12\|A^{1/2}(x-x^*)\|^2$, and $\theta=0$ is the relative
error. \Cref{thm:rate} holds verbatim for every $\theta$, and with it
\cref{cor:cost,cor:fewmv}, which use nothing else. Indeed, if $x=q(A)b$ and
$r(\lambda)=1-\lambda q(\lambda)$, then $A^{\theta}(x-x^*)=-r(A)u$ and
$A^{\theta}x^*=u$ with $u=A^{\theta-1}b$. The upper bound follows from
$\|r_D^*(A)u\|\le\|u\|/T_D(c)$. In the lower bound, the scalar instances give
$|r(\lambda)|\le\eps$ for oblivious programs as before. For adaptive programs,
keep the diagonal matrix $A$ of the proof and take
$b=A^{1-\theta}(\sqrt{w_0},\dots,\sqrt{w_D},0,\dots,0)$, so that
$u=(\sqrt{w_0},\dots,\sqrt{w_D},0,\dots,0)$ and
$\|r(A)u\|^2/\|u\|^2=\sum_iw_ir(\lambda_i)^2\ge T_D(c)^{-2}$.
\end{remark}

\section{Costs under Fast Matrix Multiplication}\label{sec:cost}

\CorCost*

\begin{proof}
In the trivial case $N=1$, the output $x=2b/((1-a)c)$ has residual polynomial
$r_1^*$ and needs no product, so $C^*=0$. Assume $N\ge2$ from now on, and put
\[
 L(M)=M\tmm+\max\bigl\{1,(N-1)2^{-M}\bigr\}\tmv .
\]

\emph{Lower bounds.} Every program in the class considered costs at least
$\min_{M\ge0}L(M)$. For an oblivious program the numbers $M$ and $V$ are
fixed, \cref{thm:rate}(a) gives $V2^M\ge N-1$, and $V\ge1$ because $N\ge2$.
For an adaptive program with $n\ge N$, the proof of \cref{thm:rate}(a)
provides one instance on which the numbers $M$ and $V$ it uses satisfy
$V2^M\ge N-1$, hence $V\ge1$, and its cost is at least $M\tmm+V\tmv$.

\emph{Upper bounds.} They use the oblivious programs of \cref{thm:rate}(b),
which cost $M\tmm+(\lceil N/2^M\rceil+M-1)\tmv$ for $0\le M<\log_2N$; because
$C^{\rm ad}_n\le C^{\rm obl}_n$, they bound both quantities.

\emph{The regime $N\le\mu+1$.} The program with $M=0$ costs
$(N-1)\tmv=L(0)$, and $L(M)\ge\tmm+\tmv=(\mu+1)\tmv\ge N\tmv$ for $M\ge1$.

\emph{Lower bound for $N\ge2\mu$.} For every $M\ge0$,
$L(M)/\tmv\ge g(M)$ with $g(y)=\mu y+(N-1)2^{-y}$. The convex function $g$ is
minimized on $\mathbb R$ at $2^{y}=(N-1)\ln2/\mu$, with value
$\mu\log_2((N-1)/\mu)+\mu\log_2(e\ln2)$, and $\log_2(e\ln2)>0.91$.

\emph{Upper bound.} Take $M=\lceil\log_2(N/\mu)\rceil$, so $2^M\ge N/\mu$ and
$M\le\log_2(N/\mu)+1$. Since $\mu\ge2$, $M<\log_2N$, and \cref{thm:rate}(b)
gives $V\le N/2^M+M\le\mu+M$. The cost is therefore at most
$(M+1)\tmm+M\tmv$, and dividing by $\tmm$ gives the stated bound.

\emph{The range $\mu+1<N<2\mu$.} Here the program with $M=0$ costs
$(N-1)\tmv$, and every program costs at least
$\min_ML(M)\ge\min\{(N-1)\tmv,\tmm\}\ge\frac N2\tmv$, so $C^*=\Theta(N\tmv)$;
the corollary does not state this range.

\emph{Exponents.} With $\kappa=n^{\gamma}$ for a constant $\gamma>0$ and
$n^{-O(1)}\le\eps\le1/2$, \cref{lem:Nsize} gives $N=n^{\gamma/2+o(1)}$. Every
program costs at least $\min\{(N-1)\tmv,\tmm\}$, as in the previous case, and
\cref{cor:fewmv} below gives a program of cost
$O(\log N)(\tmm+\tmv)=n^{\omega+o(1)}$, while $M=0$ costs $(N-1)\tmv$. Both
bounds equal $n^{\min\{2+\gamma/2,\ \omega\}+o(1)}$. For adaptive programs with
$\gamma<2$, $N=n^{\gamma/2+o(1)}\le n$ for large $n$, so the lower bounds
apply.
\end{proof}

\begin{remark}\label{rem:cg}
The condition $n\ge N$ cannot be dropped for adaptive programs: in exact
arithmetic conjugate gradients solves every system in $n$ steps~\cite{saad}, so
adaptive programs never need more than $n$ matrix--vector products.
\Cref{thm:rate} and \cref{cor:cost} concern the regime $N\le n$, in which the
condition number rather than the dimension limits Krylov methods.
\end{remark}

The optimal programs are easy to describe. Below the threshold they are
Chebyshev iteration. Above it they square about $\log_2(N/\mu)$ times, which
costs as much as a logarithmic number of matrix multiplications, and finish
with roughly $\mu$ iterations with the last squared operator.

\begin{corollary}[Few iterations]\label{cor:fewmv}
An oblivious program with $V$ iterations needs at least
$\log_2((N-1)/V)$ matrix products, and so does an adaptive one when $n\ge N$.
For $N\ge2$ there is an oblivious
program with $\lceil\log_2N\rceil-1$ products and $\lceil\log_2N\rceil$
iterations.
\end{corollary}

\begin{proof}
The first claim restates \cref{thm:rate}(a). For the second, apply
\cref{thm:rate}(b) with $M=\lceil\log_2N\rceil-1$: then $\lceil N/2^M\rceil=2$
and $V\le M+1$.
\end{proof}

With $\eps=\frac12$ this solves a linear system with
$\frac12\log_2\kappa+O(1)$ products and as many iterations, and by the
first claim no program with $O(\log\kappa)$ iterations uses fewer than
$\frac12\log_2\kappa-O(\log\log\kappa)$ products.

\paragraph{Several right-hand sides.}
For $B\in\mathbb R^{n\times k}$, a \emph{block matrix--vector product}
multiplies a listed matrix by a listed $n\times k$ block, at cost
$\tau(n,n,k)$, the cost of multiplying $n\times n$ by $n\times k$ matrices.
Listed blocks may be combined linearly and multiplied on the right by
$k\times k$ matrices for free.

\begin{proposition}\label{prop:rhs}
The statements of \cref{thm:rate} hold verbatim for the residual
$\|B-AX\|_F\le\eps\|B\|_F$, with $V$ counting block matrix--vector products.
Consequently, let $k=n^{\beta}$ and $\kappa=n^{\gamma}$ for constants
$\beta\ge0$ and $\gamma>0$, let $n^{-O(1)}\le\eps\le\frac12$, and let
$n^{\omega(1,1,\beta)+o(1)}$ be the cost of an $n\times n$ by $n\times n^{\beta}$
product. Then the least cost of an oblivious program is
$n^{\min\{\gamma/2+\omega(1,1,\beta),\ \max\{\omega,\omega(1,1,\beta)\}\}+o(1)}$,
and for $\gamma<2$ the same holds for adaptive programs.
\end{proposition}

\begin{proof}
The ladder applies to all columns at once, so the upper bound carries over. For
the lower bound, restrict to $B=[b,0,\dots,0]$: every listed block is then
$[q_1(A)b,\dots,q_k(A)b]$ with $\deg q_i$ bounded as in \cref{lem:degree}, and
the first column of the output obeys the single-vector argument. For the
cost, a program with $M=0$ pays $(N-1)\tau(n,n,k)$, and a program with $M\ge1$
pays at least $\tmm+\tau(n,n,k)$, since $V\ge1$; for an adaptive program these
counts refer to the single instance of the proof of \cref{thm:rate}(a), which
exists for $\gamma<2$ and large $n$ because then $N\le n$. The ladder with
$M=\lceil\log_2N\rceil-1$ pays $O(\log N)(\tmm+\tau(n,n,k))$.
\end{proof}

\section{Matrix Outputs}\label{sec:inverse}

We now require the output to be a matrix $X$ with $\|I-AX\|\le\eps$. The
squaring ladder no longer helps directly, because each linear factor must be
multiplied into $X$.

\subsection{Lower bound}

\begin{proposition}\label{prop:invlower}
Every product program with matrix output and the guarantee
$\|I-AX\|\le\eps$ uses at least $\log_2(N-1)$ matrix products. This holds for
oblivious programs in every dimension and for adaptive programs when $n\ge N$.
\end{proposition}

\begin{proof}
By \cref{lem:degree}, $X=q(A)$ with $\deg q\le2^M$, so $I-AX=r(A)$ with
$r(0)=1$ and $\deg r\le2^M+1$. For oblivious programs, scalar matrices
$A=\lambda I$ force $\max_{[a,1]}|r|\le\eps$, hence $2^M+1\ge N$ by
\cref{lem:extremal}. For adaptive programs, take $A$ diagonal with entries
$\lambda_0,\dots,\lambda_{N-1}$ as in \cref{lem:weights} (padded by ones);
then $\|I-AX\|\ge\max_i|r(\lambda_i)|\ge(\sum_iw_ir(\lambda_i)^2)^{1/2}$,
which exceeds $\eps$ unless $\deg r\ge N$.
\end{proof}

\subsection{Residual-polynomial steps}\label{sec:steps}

Fix an integer $t\ge2$. For $0<h<1$ define
\[
 \varphi_h(\rho)=\frac{T_t(\rho/h)}{T_t(1/h)},\qquad
 \psi_h(\rho)=\frac{1-\varphi_h(\rho)}{1-\rho},
\]
so $\psi_h$ is a real polynomial of degree $t-1$, because $\varphi_h(1)=1$.
A \emph{residual step} replaces $X$ by $X\psi_h(I-AX)$.

\begin{lemma}[One step]\label{lem:onestep}
Let $R=I-AX$ have spectrum in $[-h,h]$ and let $X'=X\psi_h(R)$. Then
$R'=I-AX'=\varphi_h(R)$, whose spectrum lies in $[-h',h']$ with
$h'=1/T_t(1/h)$. Writing $\delta=1-h$ and $\delta'=1-h'$,
\[
 \delta'\ \ge\ \frac{t^2\delta}{1+t^2\delta}\qquad\text{and}\qquad
 h'\ \le\ 2h^t.
\]
\end{lemma}

\begin{proof}
All matrices involved are polynomials in $A$ and commute, so
$I-AX\psi_h(R)=I-(I-R)\psi_h(R)=\varphi_h(R)$. On $[-h,h]$,
$|\varphi_h|\le1/T_t(1/h)$ by \cref{lem:cheb}(b). For the first inequality,
$1/h=1+\eta$ with $\eta=\delta/(1-\delta)\ge\delta$, so
$T_t(1/h)\ge1+t^2\delta$ by \cref{lem:cheb}(d), and
$\delta'=1-1/T_t(1/h)\ge t^2\delta/(1+t^2\delta)$. The second inequality is
$T_t(1/h)\ge\frac12h^{-t}$ from \cref{lem:cheb}(c).
\end{proof}

\begin{lemma}[Number of steps]\label{lem:schedule}
Let $t\ge3$, start from $X_0=I$, and apply residual steps with $h_0=1-1/\kappa$
and $h_{j+1}=1/T_t(1/h_j)$. After
\[
 J=\lceil\log_{t^2}\kappa\rceil+\bigl\lceil\log_t\max\{1,4\ln(1/\eps)\}\bigr\rceil
\]
steps, $\|I-AX_J\|\le\eps$ for every symmetric $A$ with spectrum in
$[1/\kappa,1]$.
\end{lemma}

\begin{proof}
The spectrum of $R_0=I-A$ lies in $[0,1-1/\kappa]\subseteq[-h_0,h_0]$, so by
\cref{lem:onestep} the spectrum of $R_j$ lies in $[-h_j,h_j]$, and
$\|I-AX_j\|\le h_j$. It remains to show $h_J\le\eps$.

\emph{The gap phase.} Put $u_j=1/\delta_j=1/(1-h_j)$, so $u_0=\kappa$. The
first inequality of \cref{lem:onestep} reads $u_{j+1}\le u_j/t^2+1$, hence
$u_j\le\kappa t^{-2j}+t^2/(t^2-1)$. After $J_1=\lceil\log_{t^2}\kappa\rceil$
steps, $u_{J_1}\le1+\frac98$ because $t\ge3$, so $h_{J_1}\le\frac9{17}$.

\emph{The convergence phase.} Put $g_j=2^{1/(t-1)}h_j$. The second inequality
of \cref{lem:onestep} gives $g_{j+1}\le2^{t/(t-1)}h_j^t=g_j^t$, and
$g_{J_1}\le\sqrt2\cdot\frac9{17}<0.75$. After $J_2$ further steps,
$h_{J_1+J_2}\le g_{J_1+J_2}\le0.75^{t^{J_2}}$, which is at most $\eps$ once
$t^{J_2}\ge\ln(1/\eps)/\ln(4/3)$; since $1/\ln(4/3)<4$, the stated $J_2$
suffices. If $4\ln(1/\eps)\le1$, then $\eps\ge e^{-1/4}>\frac9{17}$ and no
further step is needed.
\end{proof}

A residual step costs one product for $R=I-AX$, the products needed to form
$\psi_h(R)$, and one product for $X\psi_h(R)$. The first step costs only the
middle term, since $X_0=I$.

\begin{theorem}[Residual steps]\label{thm:steps}
Let $t\ge3$ and suppose that for every $0<h<1$ the polynomial $\psi_h$ can be
evaluated at a matrix with $e_t$ matrix products. Then
\[
 M_{\rm mat}(\kappa,\eps)\ \le\ (e_t+2)J-2,
\]
with $J$ as in \cref{lem:schedule}. In particular, with $e_3=1$,
$M_{\rm mat}(\kappa,\eps)\le\frac3{\log_29}\log_2\kappa+O(\log\log(1/\eps))$,
and $3/\log_29<0.947$.
\end{theorem}

\begin{proof}
Count the products of the $J$ steps of \cref{lem:schedule}: $e_t$ for the
first and $e_t+2$ for each other. For $t=3$, $\psi_h$ is a quadratic
$\alpha R^2+\beta R+\gamma I$, which needs the single product $R^2$. Since
$\lceil\log_9\kappa\rceil\le\frac{\log_2\kappa}{\log_29}+1$, the bound
follows.
\end{proof}

With $t=2$ the step is the Newton--Schulz step with an optimal scaling, and
$\psi_h$ is affine, so a step costs two products and the first costs none.
The gap phase of \cref{lem:schedule} works for $t=2$ with $u_j\le\kappa
4^{-j}+\frac43$, so after $\lceil\log_4\kappa\rceil$ steps $h\le\frac47$. The
convergence phase needs a different constant: cubic steps ($t=3$) give
$g_{j+1}\le g_j^3$ with $g=\sqrt2\,h\le0.81$, and $0.81^{3^J}\le\eps$ once
$3^J\ge5\ln(1/\eps)$. Hence scaled Newton--Schulz followed by
$O(\log\log(1/\eps))$ cubic steps uses $\log_2\kappa+O(\log\log(1/\eps))$
products, one per factor two of $\kappa$; the unscaled Newton--Schulz
iteration uses two per factor two.

\begin{lemma}[Real quartics with two products]\label{lem:quartic}
Let $\psi(\rho)=\sum_{k=0}^4\psi_k\rho^k$ be real with $\psi_4\ne0$. Then
$\psi(R)$ can be computed with two matrix products and real coefficients.
\end{lemma}

\begin{proof}
Put $\alpha=\psi_3/(2\psi_4)$. Then
$\psi_4(\rho^2+\alpha\rho)^2=\psi_4\rho^4+\psi_3\rho^3+\psi_4\alpha^2\rho^2$, so
$\psi(\rho)=\psi_4(\rho^2+\alpha\rho)^2+(\psi_2-\psi_4\alpha^2)\rho^2
+\psi_1\rho+\psi_0$. Form $S=R^2$ and $W=(S+\alpha R)^2$, two products, and
combine.
\end{proof}

\ThmInverse*

\begin{proof}
The lower bound is \cref{prop:invlower}. For the upper bound take $t=5$:
$\psi_h$ has degree exactly four, since $\varphi_h$ has degree five, so
\cref{lem:quartic} gives $e_5=2$, and \cref{thm:steps} gives
$M_{\rm mat}\le4J-2$ with $J=\lceil\log_{25}\kappa\rceil+\lceil\log_5
\max\{1,4\ln(1/\eps)\}\rceil$. For $\eps=\frac12$ and $\kappa>3$ we have
$c<2$, hence $N\ge2$, and \cref{lem:Nsize} gives
$\log_2(N-1)\ge\frac12\log_2\kappa-O(1)$; for $\kappa\le3$ the lower bound is
trivial.
\end{proof}

\subsection{Degree-eight steps}\label{sec:degree8}

With $t=9$ a step divides the effective condition number by $81$, and if
$\psi_h$, of degree eight, can be evaluated with three products, then a step
costs five and \cref{thm:steps} gives $\frac5{\log_281}\log_2\kappa$. The
set of polynomials computable with three products has dimension nine, the
dimension of all polynomials of degree eight~\cite{jl}, and Sastre gives
explicit evaluation formulas~\cite{sastre}. Whether a real program exists for
every member of the specific family $\psi_h$ does not follow, and we check it
numerically.

\begin{proposition}[Numerical]\label{prop:degree8}
Let $t=9$. For each of $30$ values of $h$ between $0.2$ and $1-10^{-12}$
(the values $0.2,0.3,\dots,0.9$ and $1-10^{-x}$ for
$x=1.5,2,2.5,\dots,12$), the polynomial $u\mapsto\psi_h(hu)$ agrees on
$[-1,1]$, to relative error below $5\cdot10^{-15}$ in double precision, with a
real program of the form
\[
 S=U^2,\quad P=(\alpha_0+\alpha_1U+\alpha_2S)(\beta_0+\beta_1U+\beta_2S),\quad
 Q=(\gamma_0+\gamma_1U+\gamma_2S+\gamma_3P)(\delta_0+\delta_1U+\delta_2S+\delta_3P),
\]
followed by a linear combination of $I,U,S,P,Q$, with all coefficients of
absolute value below $6$. If such programs exist for every $h\in[\frac15,1)$,
then $M_{\rm mat}(\kappa,\eps)\le\frac5{\log_281}\log_2\kappa
+O(\log\log(1/\eps))$, and $5/\log_281<0.789$.
\end{proposition}

The programs were found by nonlinear least squares, and the companion script
stores their coefficients and checks them against the exact rational
coefficients of $\psi_h$. Applied to $U=R/h$, each uses three products. For
the conditional bound, run steps with $t=9$ while $h_j\ge\frac15$ and steps
with $t=5$ afterwards. The gap phase of \cref{lem:schedule} with $t=9$ ends
after $\lceil\log_{81}\kappa\rceil$ steps at $h\le\frac{81}{161}$, one more
step gives $h\le2(\frac{81}{161})^9<\frac15$; if some $h_j<\frac15$ occurs
earlier, the switch only happens sooner. The convergence phase in the proof of
\cref{lem:schedule} uses only $g=2^{1/(t-1)}h<0.75$ at its start, which holds
for $t=5$ and $h<\frac15$, so from the switch on $O(\log\log(1/\eps))$ steps
with $t=5$ suffice. We have not proved that
the real programs exist for all $h$, so \cref{thm:inverse} states the constant
$4/\log_225$. Longer steps built the same way give larger constants: the
largest degrees known or conjectured to be fully reachable with $4$, $5$, $6$
and $7$ products are $12$, $20$, $30$ and $42$~\cite{jl}, which give
$6/\log_2169$, $7/\log_2441$, $8/\log_2961$ and $9/\log_21849$, all above
$0.79$.

\subsection{Squaring chains}\label{sec:chains}

The steps above multiply each new factor into $X$. The cheapest conceivable
programs never accumulate: they square.

\begin{definition}\label{def:chain}
A \emph{squaring chain} with $k$ products forms $Z_0=\alpha A+\beta I$ and
$Z_{i}=Z_{i-1}^2+\gamma_iI$ for $1\le i\le k$, and outputs
$X=\theta Z_k+\theta'I$. Equivalently $X=q(A)$ for a composition $q$ of $k$
quadratic polynomials with an affine map, since every real quadratic
polynomial is an affine function of $(z-z_0)^2$ for some $z_0$.
\end{definition}

A squaring chain reaches degree $2^k$ with $k$ products, the most the degree
bound allows, so if chains approximated $1/\lambda$ as well as arbitrary
polynomials of the same degree, they would attain the constant $\frac12$.
They do not seem to.

\begin{conjecture}\label{conj:chains}
There is a constant $c>\frac12$ such that every squaring chain with
$\|I-AX\|\le\frac12$ for all symmetric $A$ with spectrum in $[1/\kappa,1]$ uses
at least $c\log_2\kappa-O(1)$ products.
\end{conjecture}

\begin{table}[t]
\centering
\caption{Largest $\kappa$ on a geometric grid of $40$ points between $2$ and
$4^{k+1}$ for which numerical minimax optimization found a squaring chain with
$k$ products and $\max_{[1/\kappa,1]}|1-\lambda q(\lambda)|\le\frac12$,
compared with the largest $\kappa$ reachable by arbitrary polynomials $q$ of
degree $2^k$ (\cref{lem:extremal}). For $k=1$ every quadratic is a chain and
the grid stops at $16$.}
\label{tab:chains}
\begin{tabular}{@{}rrrr@{}}
\toprule
$k$ & chains: $\kappa$ found & ratio to $k-1$ & degree $2^k$: $\kappa_{\max}$\\
\midrule
$1$ & $16.0$ & --- & $21.4$\\
$2$ & $53.6$ & --- & $58.3$\\
$3$ & $94.6$ & $1.77$ & $187.5$\\
$4$ & $128.0$ & $1.35$ & $667.2$\\
$5$ & $179.4$ & $1.40$ & $2512.2$\\
$6$ & $256.0$ & $1.43$ & $9744.8$\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:chains} reports numerical evidence. For $k\le2$ chains nearly match
arbitrary polynomials of degree $2^k$. From $k=3$ on, the condition number
they handle grows by a factor below two per product, while arbitrary
polynomials of degree $2^k$ gain a factor approaching four. For $k=3,4,5$ we
repeated the search at three or four larger values of $\kappa$, starting each
time from $45$ to $330$ random points, and found no chain with error at most
$\frac12$; local optimization cannot certify that none exists, so the table
gives only lower bounds on what chains achieve. The
companion script stores the chains found and checks their error.

What separates chains from arbitrary polynomials is a symmetry. The innermost
quadratic is symmetric about its critical point $\lambda^*$, so every chain has
the form $q(\lambda)=p((\lambda-\lambda^*)^2)$, where $p$ is a chain with $k-1$
products, and then $p$ must approximate $w\mapsto1/(\lambda^*\pm\sqrt w)$ on
the image of $[1/\kappa,1]$. A reflection at the right end, $\lambda^*=1$,
doubles the relative distance between the interval and the image of the pole,
but it creates a square-root branch point at the end $w=0$ of the new
interval, and every later product faces the same choice again. A proof of the
conjecture would show that accumulating factors, as the residual steps of
\cref{thm:inverse} do, is necessary to approach the degree bound.

\section{Concluding Remarks and Open Problems}\label{sec:open}

The degree of the residual polynomial is the common currency of optimization
lower bounds and of algorithms built from matrix products. Measured in it, a
matrix--vector product buys the degree of the matrix it applies, and a matrix
product doubles the degree of the matrices available, so $V2^M$ is the budget.
\Cref{thm:rate} shows that this budget can be spent without loss, despite the
parity obstruction, at the price of one extra iteration per squaring. For
optimizers this means that a matrix product is worth one halving of the
remaining iterations, so fast matrix multiplication pays off once $N$ exceeds
about $\mu=n^{1/4+o(1)}$, that is, once $\kappa$ exceeds about $\sqrt n$, and
that beyond this point a factor
$\log_2(N/\mu)$ separates product programs from direct solvers that divide.

\begin{openproblem}\label{op:constant}
Determine $c^*=\limsup_{\kappa\to\infty}M_{\rm mat}(\kappa,\frac12)/
\log_2\kappa$. \Cref{thm:inverse} gives $\frac12\le c^*\le0.862$. Is $c^*>\frac12$,
that is, is computing the inverse matrix harder than solving one linear
system, measured in matrix products?
\end{openproblem}

A lower bound above $\frac12$ must use more than degree. The set of
polynomials computable with $m$ products has dimension $m^2$~\cite{jl}, much
less than $2^m$, but a low-dimensional family can still approximate one
function well; \cref{conj:chains} is the special case of chains.

\begin{openproblem}\label{op:random}
Extend \cref{thm:rate} to randomized programs that may also form products with
vectors other than $b$, as in the matrix--vector model of~\cite{dem}.
\end{openproblem}

\begin{openproblem}\label{op:convex}
Define an analogue of matrix products for smooth convex functions that are not
quadratic, for instance products of Hessians at different points, and
determine whether a product still halves the number of first-order steps
needed.
\end{openproblem}

\begin{openproblem}\label{op:sign}
Determine the constants for the matrix sign function and for inverse $p$-th
roots, which Muon and Shampoo require~\cite{muon,shampoo}, in products per
factor two of the condition number. For the sign function the order
$\Theta(\log\kappa)$ is known from composite polynomials~\cite{cheonkimkim}.
\end{openproblem}

\paragraph{Scope.}
All results concern exact arithmetic in the product-program model of
\cref{def:program}. The model excludes divisions, pivoting, access to
individual entries, and starting vectors other than $b$; a direct solver with
divisions inverts in $O(\tmm)$ operations. The theorems use the exponent
$\omega$ only through the cost of one product; the thresholds in
\cref{sec:results} instantiate them with $\omega=9/4$~\cite{square}.


\end{document}